\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=28mm]{geometry}
\usepackage{tikz}
\definecolor{ink}{HTML}{075D65}
\definecolor{rust}{HTML}{A84819}
\definecolor{slate}{HTML}{425675}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{
  pdftitle={The Kaiser--Rabinovich Helly Number Is Unbounded},
  pdfauthor={Fabien Stepho},
  pdfsubject={Discrete geometry and combinatorics. CC BY 4.0},
  pdfkeywords={Helly numbers, separated intervals, transversals, orthogonal stars},
  pdflang={en}}
\title{The Kaiser--Rabinovich Helly Number Is Unbounded}
\author{Fabien Stepho}
\date{31 December 2026}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\head}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\paper}[2]{\href{https://arxiv.org/abs/#1}{arXiv:#1} (#2)}
\begin{document}
\makeatletter
{\centering
  {\LARGE \@title\par}
  \vspace{6pt}
  {\large \@author}\enspace\textperiodcentered\enspace Independent researcher, France\par
  {\small \href{https://orcid.org/0009-0006-6271-2275}{ORCID 0009-0006-6271-2275}
  \enspace\textperiodcentered\enspace \@date
  \enspace\textperiodcentered\enspace
  \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}\par}}
\makeatother
\enlargethispage{10pt}

\begin{abstract}
The Kaiser--Rabinovich Helly number $H(d,1)$ is the least $p$ with
the following property. For every finite family whose members consist
of one convex set on each of $d$ disjoint lines, if every subfamily of
at most $p$ members has a common point, then the family admits a
transversal with one point per line. We prove that
$H(d,1)=\Omega((\log d/\log\log d)^{1/3})$, answering the divergence
question of Kaiser and Rabinovich (1999). We construct full separated
$d$-intervals using weak regularity and a digraph of large directed girth. The same bound holds for the colorful orthogonal star parameters
$h_d$ and $c_d$ of Mart\'inez-Sandoval and Olvera-Sampieri.
\end{abstract}

\section{One point on each track}\label{sec:idea}

A \emph{full separated $d$-interval} consists of one nonempty compact
interval on each of $d$ disjoint copies of $\R$, called \emph{tracks}.
We call a finite family $p$-wise intersecting if every subfamily of at
most $p$ members has a common point on some track. The track may depend
on the subfamily.

A \emph{schedule} chooses one point per track and \emph{covers} a family
if its points form a transversal. Allowing arbitrary convex sets on the tracks, let $H(d,1)$ be the least
$p$ for which $p$-wise intersection forces a covering schedule.
Kaiser and Rabinovich \cite[\S\S4, 7]{KR} proved
$H(d,1)\le\lfloor\log_2(d+1)\rfloor+1$ and $H(3,1)=3$ but did not know
if $H(d,1)>3$ was possible.

\begin{theorem}\label{thm:main}
For each integer $p\ge1$ there is an integer $d_p$ such that for
all $d\ge d_p$ there is a $p$-wise intersecting family of full separated
$d$-intervals with no transversal
consisting of one point on each track. For $p\ge3$ one can take
$d_p\le\exp(Cp^3\log p)$ for an absolute constant $C$.
\end{theorem}

\head{Two points on one track}
In each example two points on the first track pierce the whole family.
One point would extend to a covering schedule, so the ordinary transversal
number is $\tau=2$. This already occurs for pairs on three tracks
\cite[Figure~1, left]{BGS}.

From any such counterexample the ray reduction in
\cite[proof of Proposition~3.1]{KR} yields one with $\tau=2$. Replace each member by all
$2^d$ choices of one ray per track, $[a,\infty)$ or $(-\infty,b]$ for
$[a,b]$. Any set of at most $p$ replacements inherits a common point.
A schedule missing an original misses one ray on each track, hence one
replacement. Truncate all rays on each track to a segment containing the
original intervals. Its ends pierce the family.

\head{One person for each schedule}
Think of tracks as days and of members as people's intervals of availability.
For each schedule on the grid $1,\ldots,n$ with $n\ge2$, introduce a
person who cannot attend at any of its chosen times. On each day take
the convex hull of all grid points strictly to one side of the scheduled
time. Can we choose nonempty sides so that any $p$ people can still meet?

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=0.78cm,y=0.78cm,font=\small]
  \foreach \i in {1,...,12} \node[slate] at (\i,2.65) {\i};
  \foreach \r/\name/\xx/\leftend/\rightend/\pivot/\last in
           {2/A/2/3/12/3/10,1/B/9/1/8/4/7,0/C/5/6/12/6/7}{
    \filldraw[fill=ink!12,draw=ink!65,line width=.45pt,rounded corners=.9pt]
      (\pivot-.25,\r-.27) rectangle (\last+.25,\r+.37);
    \node[anchor=east] at (.51,\r) {$\name$};
    \draw[slate!45] (1,\r)--(12,\r);
    \foreach \i in {1,...,12} \draw[slate!50] (\i,\r-.065)--(\i,\r+.065);
    \draw[ink,line width=2.3pt] (\leftend,\r)--(\rightend,\r);
    \foreach \i in {\leftend,\rightend} \fill[ink] (\i,\r) circle (2.1pt);
    \draw[rust,line width=1.15pt] (\xx-.095,\r-.095)--(\xx+.095,\r+.095)
                                 (\xx-.095,\r+.095)--(\xx+.095,\r-.095);
    \fill[slate] (\pivot,\r+.09)--(\pivot-.11,\r+.27)--(\pivot+.11,\r+.27)--cycle;
    \node[anchor=west,slate] at (12.45,\r) {$\theta=\pivot$};
    \node[anchor=west,ink] at (14.2,\r) {$[\pivot,\last]$};
  }
\end{tikzpicture}
\caption{Three people on a single day. Each cross marks a time $u$ to
miss and each triangle a threshold $\theta$. Keep the interval to the right
of $u$ if $u\le\theta$ and to the left otherwise. The shaded blocks are nested.}\label{fig:day}
\end{figure}

Read Figure~\ref{fig:day} from top to bottom. \emph{If a block contains
the threshold and avoids the cross, the whole block survives.}
The final block $[6,7]$ lies in the intersection $[6,8]$.
Only nesting matters here. In Section~\ref{sec:blocks} we use equal subdivisions.

We must assign thresholds \emph{before} we know which group wants to
meet. Each person gets a column of a fixed table of thresholds, one row
per day. Columns may be shared. If a schedule copies its own column, its
cross always coincides with the threshold, so no block works.

A weak regularity argument singles out a small set of columns for each
schedule. When we prescribe values in at most $p$ columns, ignoring
those outside this set barely changes the probability that the schedule
hits a given block on a random row. We give each schedule a column outside
its set. This column may belong to another schedule's set. A digraph lets
us avoid cycles of such dependencies in every group of size at most $p$.

Given the group, we process each column before those that depend on
it. At each step we choose a subblock that the relevant schedules are
unlikely to hit and prescribe an entry in it. On some row all these
schedules miss their blocks, so everyone can meet in the smallest one.

\section{Consequences and related questions}\label{sec:results}

Kaiser and Rabinovich \cite[Definitions 1.1 and 1.2]{KR} write $(n,d)$
for our $(d,D)$. Each member has one convex component in each of $d$
copies of $\R^D$. A family is \emph{strongly intersecting} if it has a
common point in one copy and \emph{weakly intersecting} if it admits a
transversal with one point per copy. Their $H(d,D)$ is the least $p$
for which $p$-wise intersection forces weak intersection in every finite
family. Here $\log$ denotes the natural logarithm.

\begin{corollary}\label{cor:growth}
There is an absolute $c>0$ such that for all large $d$ and all integers $D\ge1$,
\[
 c\left(\frac{\log d}{\log\log d}\right)^{1/3}
 \le H(d,1)\le H(d,D)\le \bigl(\lfloor\log_2(d+1)\rfloor+1\bigr)^D.
\]
Thus $H(d,D)\to\infty$ as $d\to\infty$, answering the limit question
in \cite[Problem~7.1]{KR}.
\end{corollary}
\begin{proof}
Take $p=\lfloor c(\log d/\log\log d)^{1/3}\rfloor$ with $Cc^3\le1$.
For large $d$ we have $p\ge3$ and $\log p\le\log\log d$, so
Theorem~\ref{thm:main} gives $d_p\le d$ and $H(d,1)>p$.
For $D>1$, replace every interval $I$ by $I\times[0,1]^{D-1}$.
Intersections persist and any transversal with one point per copy
projects to a covering schedule. The upper bound is
\cite[Theorems~4.5 and~6.1]{KR}.
\end{proof}
Our bounds leave open whether $H(d,1)=\Theta(\log d)$.

\head{One point per track}
Bj\"orner, Matou\v{s}ek and Ziegler \cite[after Theorem~2.6 in the preprint]{BMZ} ask
whether $p$-wise intersection for some absolute $p$ guarantees a
\emph{multipoint}, a transversal with one point per track.
Bar\'at, Gy\'arf\'as and S\'ark\"ozy \cite[Question~1]{BGS} attribute
the question for $k$-wise intersection, $k\ge3$, to Kaiser and Rabinovich.
Theorem~\ref{thm:main} answers both questions negatively. Take $p=k$ for each fixed $k\ge3$ and rescale to disjoint segments for
the first question. Our examples have more than $k$ distinct members,
since otherwise they would share a point.
For $N\ge k$ members on $d\ge2$ tracks, $k$-wise intersection does
guarantee coverage of at least $(k-1)N/(k+1)$ members \cite[Theorem~2]{BGS}.

\head{Unrestricted transversals}
For separated $d$-intervals, Matou\v{s}ek \cite[Theorem~1.1(ii)]{M}
gave pairwise intersecting examples with $\tau=\Omega(d^2/(\log d)^2)$.
For fixed $p\ge2$, Zerbib \cite[Theorem~1.1]{ZP} proved that $p$-wise
intersection implies $\tau\le d^{p/(p-1)}$ in this setting.
Our examples leave open whether some absolute $p$ forces $\tau\le d$.
On a single line, for $p$-wise intersecting families of unions of at most
$d$ intervals, the maximum of $\tau$ is $\Theta_p(d^{p/(p-1)})$ by Zerbib
\cite[Theorem~1.2]{Z} and Keller \cite[Theorem~1]{K}.

\head{Colorful variants}
An orthogonal star in $\R^d$ is the union of the hyperplanes
$z_i=y_i$ through its center $y$. Each coordinate projection of a
nonempty compact connected set is a nonempty compact interval. The set
meets $z_i=t$ precisely when its $i$th projection contains $t$.
Conversely, taking the product of the intervals gives a box.
Thus a common point on a track corresponds to a common axis-parallel
hyperplane transversal, and a covering schedule to an orthogonal star
transversal \cite[Proposition 2.1]{MO}.

In the interval formulation of \cite[Problem 1.2]{MO}, each color class is a finite nonempty family
of full separated $d$-intervals. A rainbow selection uses each color at
most once. With $d+1$ classes, $h_d$ is the least $k$ such that some
class has a covering schedule whenever every rainbow selection of at
most $k$ members has a common point. The parameter $c_d$ is the least
number of classes for which the same conclusion follows if every full
rainbow selection has a common point. This also covers partial selections,
since each extends to a full one. The $2d$ boxes of
\cite[Proposition~5.3]{MO} give $h_d,c_d\ge3$ for $d\ge3$.

\begin{corollary}\label{cor:colors}
Both $h_d$ and $c_d$ are $\Omega((\log d/\log\log d)^{1/3})$.
In particular $h_d\to\infty$ and $c_d\to\infty$ as $d\to\infty$,
answering both questions about these limits in \cite[\S7]{MO}.
\end{corollary}
\begin{proof}
Use the same family from Theorem~\ref{thm:main} in every color, as in
the argument following \cite[Proposition 5.3]{MO}. Even if a member is
chosen in several colors, a selection of size at most $p$ involves at
most $p$ distinct members. The selected members have a common point on some track,
while no class has a covering schedule. Thus $h_d>p$ by taking $d+1$ classes, and $c_d>p$ by taking
\emph{each} number of classes from $1$ to $p$ in turn. Take $p$ as in
Corollary~\ref{cor:growth}.
\end{proof}

For comparison, \cite[Theorems 2.4 and 1.3]{MO} give the upper bounds
$h_d\le\lfloor\log_2(d+1)\rfloor+1$ and $c_d\le\lfloor\log_2 d\rfloor+2$.

\section{Finding a common block}\label{sec:blocks}

Fix $p\ge3$ and write $[b]=\{1,\ldots,b\}$. To allow $p$ successive
subdivisions into $M=2p^2$ blocks, take $n=2M^p$ grid points and
$m=n-1$ possible thresholds. The table $J$ has entries in $[m]$, one
row per track and a finite nonempty set $V$ of columns. Let $P$ be the
uniform law on row indices $t\in[d]$ and write $J_v=J_v(t)$ for the entry
in column $v$. A \emph{cylinder} prescribes one value in each of a
possibly empty set of columns.

A grid schedule $x:[d]\to[n]$ may depend on the entire table and even
distinguish identical rows by their indices. We want to prescribe a
threshold in a block that $x(t)$ is unlikely to hit and keep that
probability small. We require two properties, with $k$ depending only on $p$.

\head{Stability}
Every cylinder $T$ on at most $p$ columns has positive probability.
For each $x$ there is a set $C(x)$ of at most $k$ columns with the
following property. Given any such $T$, keep only its prescriptions
in $C(x)$ to obtain $B$. For every block $I$ of consecutive integers
in $[n]$, writing $x$ for $x(t)$ in events, we have
\begin{equation}\label{eq:stability}
 \left|P(x\in I\mid T)-P(x\in I\mid B)\right|\le \frac{1}{4p}.
\end{equation}

\head{Ordering}
There is a loopless digraph on $V$ of directed girth greater than $p$.
Each set of at most $k$ vertices has a common predecessor, a vertex
sending an arc to each member of the set.

For each $x$ choose a common predecessor $r(x)$ of $C(x)$ as its
threshold column. Since $r(x)\notin C(x)$, prescribing $J_{r(x)}$ in $T$
does not affect $B$ in \eqref{eq:stability}. If $r(x')\in C(x)$,
we need to fix the value of $J_{r(x')}$ before choosing a block for $x$.
The arc $r(x)\to r(x')$ records this dependence. Such dependencies
are acyclic within any group of at most $p$ schedules.

\begin{lemma}\label{lem:blocks}
If both properties hold, the family indexed by all $x:[d]\to[n]$
with intervals
\begin{equation}\label{eq:rule}
 F_x(t)=
 \begin{cases}
 [x(t)+1,n] &\text{if }x(t)\le J_{r(x)}(t),\\
 [1,x(t)-1] &\text{if }x(t)>J_{r(x)}(t)
 \end{cases}
\end{equation}
on track $t$ is $p$-wise intersecting and admits no covering schedule.
\end{lemma}

\begin{proof}
Both branches give nonempty intervals since $1\le J_{r(x)}(t)<n$.
Every grid schedule $x$ misses $F_x$ on every track. Rounding a real
point in $[1,n]$ up to the next integer, leaving integers fixed, preserves
every hit since all endpoints are integers. Points outside $[1,n]$ hit
nothing and can be moved to $1$. Thus no real schedule covers the family.

Take $p$ grid schedules $x_i$, allowing repetitions to include smaller
nonempty groups. Put $r_i=r(x_i)$, $C_i=C(x_i)$ and $R=\{r_i:i\in[p]\}$.
The graph induced by $R$ is acyclic, since a cycle would have length
at most $|R|\le p$. Order the $q=|R|$ vertices as $v_1,\ldots,v_q$
by successively removing a sink of the remaining graph. If $r_i=v_s$, then
\[
  C_i\cap R\subseteq\{v_1,\ldots,v_{s-1}\}.
\]
The table $J$ and all assignments $r(x)$ are fixed. We choose target
values $\theta(v_s)$ in this order and seek a row $t$ with
$J_{v_s}(t)=\theta(v_s)$ for all $s$.

Start with $I_0=[n]$. At step $s$, for each $i$ with $r_i=v_s$, let $B_i$
prescribe the values of $\theta$ on $C_i\cap R$. All of these values have
already been chosen. Divide $I_{s-1}$ into $M$ consecutive blocks of
equal size. For each such $i$, fewer than $2p$ blocks $I$ have
$P(x_i\in I\mid B_i)>1/(2p)$. Even if all $p$ schedules share the same
column, at most $p(2p-1)<M$ blocks are ruled out. Choose one remaining
block $I_s$ and put $\theta(v_s)=\min I_s$. Since $|I_s|=2M^{p-s}\ge2$,
this is an allowed threshold in $[m]$.

Let $T$ prescribe $\theta$ on $R$. For $r_i=v_s$ it restricts to $B_i$ on $C_i$, so \eqref{eq:stability} gives
\[
 P(x_i\in I_s\mid T)\le P(x_i\in I_s\mid B_i)+\frac1{4p}
 \le\frac3{4p}.
\]
By the union bound, on at least a quarter of the rows satisfying $T$,
all $x_i$ simultaneously avoid their assigned blocks. Fix one such row $t$. For
$r_i=v_s$ the threshold is the minimum of $I_s$ and $x_i(t)$ lies
outside $I_s$. Thus $F_{x_i}(t)$ contains all of $I_s$ by \eqref{eq:rule},
as in Figure~\ref{fig:day}. Since the blocks are nested, the intervals
all contain the convex hull of $I_q$.
\end{proof}

\section{Sampling the threshold table}\label{sec:sample}

Under the uniform product law $P_0$, a cylinder is a subset of $[m]^V$.
Under $P$, it consists of the row indices satisfying the same prescriptions.
We evaluate schedules only under $P$.

For divergence alone, taking all $m^{|V|}$ rows gives exact agreement
on cylinders and hence stability by Lemma~\ref{lem:predict}. To bound
$d_p$ we sample fewer rows before seeing any schedule.

In proving \eqref{eq:stability} we will sum errors over at most $n$
values of $x$ and condition on an event of product probability as small
as $m^{-p}$. To keep the final error below $1/(4p)$, set
\[
 \delta=\frac{m^{-p}}{64pn},\qquad \varepsilon=\delta^2,
 \qquad k=\lceil p/\delta^2\rceil .
\]

\begin{lemma}\label{lem:sample}
For any finite nonempty $V$ there is a table with
\begin{equation}\label{eq:rows}
 d=\left\lceil
 \frac{\log(4(1+m|V|)^{2p})}{2\varepsilon^2}
 \right\rceil
\end{equation}
rows such that
\begin{equation}\label{eq:cylinders}
 |P(U)-P_0(U)|\le\varepsilon
 \quad\text{for every cylinder $U$ on at most $2p$ columns}.
\end{equation}
\end{lemma}
\begin{proof}
Sample $d$ independent rows from $P_0$. For a fixed cylinder,
\eqref{eq:cylinders} fails with probability at most $2e^{-2d\varepsilon^2}$
by Hoeffding's inequality \cite[Theorem~1]{H}. Indeed, for Bernoulli $Y$,
$\log\E e^{s(Y-\E Y)}\le s^2/8$ since its value and slope vanish at zero
and its second derivative is a tilted Bernoulli variance, at most $1/4$.
For the sum $S$ of the $d$ centered indicators, independence gives
$\log\E e^{sS}\le ds^2/8$. Apply the exponential Markov bound with
$s=\pm4\varepsilon$.
A list of $2p$ column-value pairs with blanks allowed encodes any such cylinder.
Summing over at most $(1+m|V|)^{2p}$ lists bounds the failure probability by $1/2$.
\end{proof}

\begin{lemma}[Stability under conditioning]\label{lem:predict}
Every table satisfying \eqref{eq:cylinders} has the stability
property of Section~\ref{sec:blocks} with $k=\lceil p/\delta^2\rceil$.
\end{lemma}
\begin{proof}
A cylinder on at most $p$ columns has probability at least
$m^{-p}-\varepsilon>0$. Fix any grid schedule $x:[d]\to[n]$ and
put $f_a=\ind_{\{x=a\}}$ for $a\in[n]$.

\emph{Approximation.} We approximate the $f_a$ in their correlations
with indicators of cylinders on at most $p$ columns. We adapt the energy
decrement argument of Frieze and Kannan \cite{FK} as presented by Trevisan,
Tulsiani and Vadhan \cite[proof of Theorem~4.1, first algorithm]{TTV},
tracking the total error across all $a$.

Start with $g_a=0$ for all $a$. Whenever a cylinder $U$ on at most $p$
columns and a value $a$ satisfy
\[
  \left|\E_P[(f_a-g_a)\ind_U]\right|>\delta,
\]
add $\sigma\delta\ind_U$ to $g_a$, where $\sigma$ is the sign of the
expectation. The error $\sum_a\E_P[(f_a-g_a)^2]$ starts at $1$ and
drops at each update by
\[
  2\delta\left|\E_P[(f_a-g_a)\ind_U]\right|-\delta^2P(U)>\delta^2.
\]
Thus there are fewer than $\delta^{-2}$ updates. Let $C(x)$ be the set
of all columns used by these cylinders. It has size at most $k$.
Each update contributes a coefficient of absolute value $\delta$, so
\[
  g_a=\sum_j c_{a,j}\ind_{U_{a,j}},\qquad
  \sum_{a,j}|c_{a,j}|\le\delta^{-1}.
\]
This construction works for every $x$ without a union bound over schedules.

\emph{Conditioning.} Take a cylinder $T$ on at most $p$ columns, write $B$ for its restriction
to $C(x)$ and $G$ for its remaining prescriptions. If $U$ was used in
an update, then $U\cap B$ and $G$ use disjoint columns. Hence
\[
 P_0(U\cap T)=P_0(U\cap B)P_0(G).
\]
Both $U\cap T$ and $U\cap B$ are empty or cylinders on at most $2p$
columns. Applying \eqref{eq:cylinders} to each gives
\[
 |P(U\cap T)-P(U\cap B)P_0(G)|\le 2\varepsilon .
\]
This is why \eqref{eq:cylinders} is needed on up to $2p$ columns.
By linearity and the bound on the sum of absolute coefficients,
\[
 \left|\E_P[g_a\ind_T]-\E_P[g_a\ind_B]P_0(G)\right|
 \le 2\varepsilon/\delta.
\]
The stopping condition on $T$ and $B$ lets us replace $g_a$ by $f_a$
at an additional cost of at most $2\delta$. Hence
\begin{equation}\label{eq:transfer}
 \left|P(x=a,T)-P(x=a,B)P_0(G)\right|
 \le 2\delta+2\varepsilon/\delta=4\delta .
\end{equation}
Also $|P(T)-P(B)P_0(G)|\le2\varepsilon$ by the same comparison with
$P_0$. Summing \eqref{eq:transfer} over $a\in I$ and subtracting
$P(x\in I\mid B)P(T)$ from $P(x\in I,T)$ now gives
\[
 \left|P(x\in I\mid T)-P(x\in I\mid B)\right|
 \le\frac{4n\delta+2\varepsilon}{m^{-p}-\varepsilon}\le\frac1{4p}.
\]
In the last step use $\varepsilon\le\delta$ and
$m^{-p}-\varepsilon\ge m^{-p}/2$. Independence was used only under $P_0$.
\end{proof}

\section{Ordering the columns}\label{sec:graph}

The existence of a digraph with the ordering property follows
from Anbalagan et al.\ \cite[Theorem~11]{A} with parameters $(p+1,k)$.
For the size bound we use Lockhart's tree construction
\cite[Lemma~2.4]{L}, a variant of a construction of L\'echine and
Seiller \cite[\S5.2]{LS}.

\begin{lemma}\label{lem:graph}
For $k\ge2$ and $p\ge3$ the ordering property of
Section~\ref{sec:blocks} can be met with
$|V|\le h^h$, where $h=1+k+\cdots+k^p$.
\end{lemma}
\begin{proof}
A vertex is an ordered complete $k$-ary tree of depth $p$ whose $h$
nodes are colored from $h$ colors, without repetition along any path
from the root to a leaf. There are at most $h^h$ such colorings.
Draw an arc $u\to v$ if one of the $k$ trees
hanging from the root of $u$ equals $v$ with its last level removed,
including all colors and the order of the children.

Given a nonempty set of at most $k$ such trees, truncate each by one level
and hang the results from a new root, repeating trees to fill the slots.
The $h-1$ nodes below the root leave a color free for it.
The new tree is a common predecessor. For the empty set any tree works.

Consider a directed walk $T_0\to T_1\to\cdots\to T_\ell$ with
$1\le\ell\le p$. For each arc $T_{i-1}\to T_i$ choose a witnessing
child index $j_i$. We claim that the subtree reached in $T_0$ by following
$j_1,\ldots,j_i$ is $T_i$ truncated to depth $p-i$. This holds at $i=0$.
Taking child $j_{i+1}$ in that truncation gives the same child of $T_i$
truncated to depth $p-i-1$, which by the next arc is $T_{i+1}$ truncated
to that depth. The root color of $T_\ell$ thus occurs at depth
$\ell$ in $T_0$. Since colors do not repeat along a path from the
root, the two root colors differ and the walk cannot close.
\end{proof}

\section{The number of tracks}\label{sec:count}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The parameters $M,n,m,\delta,\varepsilon,k$ depend only on $p$.
Choose $V$ and its digraph by Lemma~\ref{lem:graph}, then the table
by Lemma~\ref{lem:sample}. Lemmas~\ref{lem:predict} and~\ref{lem:blocks}
give the required family on the $d$ tracks of \eqref{eq:rows}.

Since $n=2(2p^2)^p$, we have $\log n=O(p\log p)$. The factor $m^{-p}$ in $\delta$
gives $\log(1/\delta)=O(p^2\log p)$ and hence $\log k=O(p^2\log p)$.
The depth of the tree contributes one more factor of $p$, since
$\log h=O(p\log k)=O(p^3\log p)$. Thus
\[
  \log |V|\le h\log h=\exp(O(p^3\log p)).
\]
The row count in \eqref{eq:rows} depends only logarithmically on $|V|$.
Taking this count as $d_p$ and using $\varepsilon=\delta^2$ gives
\[
 d_p=O\bigl(\delta^{-4}p\log(1+m|V|)\bigr)=\exp(O(p^3\log p)).
\]

\emph{Adding tracks.} To add $b$ tracks, make one copy of each member
for every word in
$\{0,1\}^b$. Keep its original intervals and give each copy the
singleton indicated by its bit on each new track. All required intersections
persist on the original tracks. Every schedule misses an original member on the old tracks,
and we can choose its copy bit by bit to miss all new points as well.
Finally, the case $p=3$ also supplies the examples for $p=1,2$.
\end{proof}

\clearpage
\section*{Statement on AI use and verification}

Fabien Stepho directed the research. AI agents using GPT-6.3 Astra Max (OpenAI) and Claude Opus 5.6 (Anthropic)
developed the construction and proofs, searched the literature, wrote and
illustrated the paper, and formalized the results in Lean. Separate AI
reviewers checked the arguments and citations and compared the formal
statements with the paper and the original questions. The author personally
reran the Lean verification. No human verification of the written proofs
or of the translation into Lean is claimed.

The \href{https://github.com/fstepho/interval-divergence-lean/tree/v1.0.0}{Lean~4 companion
\texttt{IntervalDivergence} v1.0.0} proves
Theorem~\ref{thm:main} and the lower bounds in
Corollaries~\ref{cor:growth} and~\ref{cor:colors} by giving counterexamples
for every test size up to the stated rate. It covers all component
dimensions $D\ge1$ and realizes both colorful examples with boxes.
It uses Lemma~\ref{lem:blocks} with stability for all grid subsets, proved
by the argument of Lemma~\ref{lem:predict}. The sampling estimate and
digraph differ from Lemmas~\ref{lem:sample} and~\ref{lem:graph}.
The ray reduction, $\tau=2$, the comparison of minima, the cited upper
bounds and the deductions about limits remain on paper. The Lean kernel
and con-ron checked the same proof export. The companion's
\href{https://github.com/fstepho/interval-divergence-lean/tree/v1.0.0#proof-map}{proof map}
details the correspondence.

\end{document}